\documentclass[11pt,twoside]{article}
\usepackage{amssymb,amsmath,amsfonts,amsthm,mathrsfs,microtype,xcolor}
\definecolor{brblue}{RGB}{23,49,150}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=brblue,citecolor=brblue,urlcolor=brblue]{hyperref}
\hypersetup{pdftitle={Sharp Logarithmic Conditions for the Lusin Conjecture on Closed Manifolds},pdfauthor={Jiecheng Chen, Dashan Fan, Shengrui Lin, Ziyao Liu}}
\allowdisplaybreaks[2]\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\N}{\mathbb N}

\newcommand{\vol}{\operatorname{vol}}

\begin{document}
\baselineskip=15pt
\arraycolsep=2pt
\title{\bfseries\Large Sharp Logarithmic Conditions for the Lusin Conjecture on Closed Manifolds}
\newcommand{\authorblock}{%
 \begin{minipage}{\textwidth}\centering
 {\large\bfseries
 Jiecheng Chen\textsuperscript{1}\quad
 Dashan Fan\textsuperscript{1,2}\quad
 Shengrui Lin\textsuperscript{1,\ensuremath{\ast}}\quad
 Ziyao Liu\textsuperscript{3}\par}
 \vspace{0.8em}\small
 \textsuperscript{1}\,School of Mathematical Sciences,
 Zhejiang Normal University, Jinhua 321004, China\par
 \vspace{0.25em}
 \textsuperscript{2}\,Department of Mathematical Sciences,
 University of Wisconsin--Milwaukee,\\
 Milwaukee, WI 53211, USA\par
 \vspace{0.25em}
 \textsuperscript{3}\,General Education College (Department of Military and Physical Education),\\
 Jinhua University of Vocational Technology, Jinhua 321016, China\par
 \vspace{0.65em}
 \renewcommand{\arraystretch}{1.12}%
 \begin{tabular}{@{}l@{\enspace}l@{\qquad}l@{\enspace}l@{}}
 \textit{J. Chen} &
 \href{mailto:jcchen@zjnu.edu.cn}{\nolinkurl{jcchen@zjnu.edu.cn}} &
 \textit{D. Fan} &
 \href{mailto:fan@uwm.edu}{\nolinkurl{fan@uwm.edu}}\\
 \textit{S. Lin} &
 \href{mailto:linshengrui@zjnu.edu.cn}{\nolinkurl{linshengrui@zjnu.edu.cn}} &
 \textit{Z. Liu} &
 \href{mailto:zyliu0604@163.com}{\nolinkurl{zyliu0604@163.com}}
 \end{tabular}
 \end{minipage}%
}
\author{\authorblock}\date{}
\makeatletter
\def\@maketitle{%
 \begin{center}
 \linespread{1.1}\selectfont
 {\@title\par}%
 \ifx\@author\@empty\else\vskip1.5em{\large\@author\par}\fi
 \end{center}%
}
\makeatother
\begingroup
\hypersetup{urlcolor=black}
\maketitle
\renewcommand{\thefootnote}{\ensuremath{\ast}}%
\footnotetext[1]{Corresponding author.}
\endgroup
\vspace{0.45em}
\begin{center}
\begin{minipage}{15.2cm}\small
\textbf{Abstract}\quad
Let $n\ge2$. We establish sharp logarithmic conditions for
almost everywhere convergence of spectral partial sums on closed
Riemannian $n$-manifolds. Over the class of all smooth metrics,
the optimal spectral weight is $\log(2+t)$ for unrestricted radii.
For sets of radii $\mathcal R$ satisfying
\[
\#(\mathcal R\cap[2^m,2^{m+1}))\le C(1+m)^B,
\qquad m\in\Z_{\ge0},\quad C>0,\ B\ge0,
\]
the optimal weight over the class of such radius sets is
\[
\begin{cases}
	\log\log(e^e+t), & B>0,\\
	1, & B=0.
\end{cases}
\]
The same conditions characterize the associated strong and weak
$L^2$ maximal estimates. Sharpness is established by continuous
functions whose partial sums are unbounded on sets of relative volume
arbitrarily close to one. We also establish a transference principle
for weighted maximal estimates on closed flat manifolds.
\end{minipage}
\end{center}

\section{Introduction}
Let $(M,g)$ be a nonempty smooth closed Riemannian manifold of
dimension $n\ge2$, with volume measure $\dd V_g$. Set
$P_g=\sqrt{-\Delta_g}$, where $-\Delta_g$ is the nonnegative
Laplace--Beltrami operator. Denote the distinct eigenvalues of $P_g$ by
$0=\lambda_1<\lambda_2<\cdots$ and the associated orthogonal
projections by $\Pi_{\lambda_j}^g$. For a Borel multiplier $m:[0,\infty)\to\mathbb C$, the spectral calculus is given by
\[
 m(P_g)f=\sum_{j\ge1}m(\lambda_j)\Pi_{\lambda_j}^g f
\]
on the domain where the series converges in $L^2(M)$.
For $f\in L^2(M)$ and $R\ge0$, put
\[
 S_R^g f(x)=\sum_{\lambda_j\le R}\Pi_{\lambda_j}^g f(x),
 \qquad S_*^g f(x)=\sup_{R\ge0}|S_R^g f(x)|.
\]
Each $\Pi_{\lambda_j}^g$ includes the entire eigenspace, without splitting
multiple eigenvalues. Thus there are only finitely many distinct cutoffs on
any bounded radius interval, and the supremum is measurable.
On the standard flat torus these are the spherical partial sums of
Fourier series, up to normalization of the radius. The higher-dimensional
Lusin problem asks whether such sums converge almost everywhere for
every square-integrable function. The one-dimensional problem was
settled by Carleson~\cite{Car}; see also Hunt~\cite{Hunt}.
For the spherical Fourier integrals on $\R^n$, $n\ge2$,
Carbery and Soria~\cite{CS} obtained almost everywhere convergence
under a logarithmic regularity condition. Related results for
spectral sums on Lie groups were established by Meaney, M\"uller and
Prestini~\cite{MMP}. Chen, Duong and Yan~\cite[Theorem~1.2]{CDY}
proved that a logarithmic weight suffices for operators with discrete
spectrum and polynomial eigenvalue counting. By the Weyl
estimate~\cite{Hor}, this gives
\[
 \|S_*^g f\|_{L^2(M)}
 \lesssim_g \|\log(2+P_g)f\|_{L^2(M)}
\]
on every closed Riemannian manifold.

Recently, Zhang~\cite[Section~6]{Zhang} obtained an $L^2$ divergence
example on $\T^n$ for metrics arbitrarily close to the standard flat
metric. Chen, Fan, Lin and Liu~\cite[Theorem~1.3(ii)]{CFLL}
strengthened this to continuous functions with divergence on sets of
relative volume arbitrarily close to one. In contrast, the
double-logarithmic regularity problems for the standard flat torus
and Euclidean space are studied in~\cite{Torus,Euclidean}.
The purpose of this paper is to characterize the logarithmic
regularity required for convergence over the class of all smooth
metrics, and to determine how this threshold changes when the
set of radii is restricted.

For a finite nondecreasing weight $\omega:[0,\infty)\to[1,\infty)$,
let
\[
 \begin{gathered}
 \|f\|_{\omega,g}^2
 =\sum_{j\ge1}\omega(\lambda_j)^2
       \|\Pi_{\lambda_j}^g f\|_{L^2(M)}^2,\\
 X_{\omega}(M,g)=\{f\in L^2(M):\|f\|_{\omega,g}<\infty\}.
 \end{gathered}
\]
Thus $\|f\|_{\omega,g}=\|\omega(P_g)f\|_{L^2(M)}$.
The first result is as follows.

\begin{thm}\label{thm:main}
Let $n\ge2$ and let $\omega:[0,\infty)\to[1,\infty)$ be a finite nondecreasing function. The following assertions are equivalent:
\begin{enumerate}
\item $\displaystyle\liminf_{t\to\infty}\frac{\omega(t)}{\log(2+t)}>0$;
\item For every closed Riemannian $n$-manifold $(M,g)$ and every $f\in X_\omega(M,g)$,
\[
 \|S_*^g f\|_2\lesssim_{g,\omega}\|f\|_{\omega,g};
\]
\item For every such manifold and every $f\in X_\omega(M,g)$,
\[
 \|S_*^g f\|_{L^{2,\infty}(M,g)}\lesssim_{g,\omega}\|f\|_{\omega,g};
\]
\item On every such manifold, $S_R^g f\to f$ almost everywhere as $R\to\infty$ whenever $\|f\|_{\omega,g}<\infty$;
\item On every such manifold, $S_*^g f<\infty$ almost everywhere for every real-valued $f\in C(M)$ with $\|f\|_{\omega,g}<\infty$.
\end{enumerate}
The equivalence remains valid if the underlying nonempty closed smooth $n$-manifold $M$ is fixed and $g$ ranges over all smooth Riemannian metrics on $M$.
\end{thm}

\begin{thm}\label{thm:div}
Let $n\ge2$ and let $\omega$ be as in Theorem~\ref{thm:main}. Suppose that
\begin{equation}\label{eq:liminf}
 \liminf_{t\to\infty}\frac{\omega(t)}{\log(2+t)}=0.
\end{equation}
Given a nonempty closed smooth $n$-manifold $M$ and $0<\varepsilon<1$, there exist a smooth Riemannian metric $g$ and $f\in C(M;\R)$ such that
\[
 \|f\|_{\omega,g}<\infty,\qquad
 \vol_g\{x:\limsup_{R\to\infty}|S_R^gf(x)|=\infty\}
 >(1-\varepsilon)\vol_g(M).
\]
If $M=\T^n$, the metric $g$ can be chosen in any prescribed $C^\infty$ neighborhood of the standard flat metric.
\end{thm}

For $B\ge0$ and $C>0$, let $\mathcal A_{B,C}$ be the class of sets $\mathcal R\subset[0,\infty)$ satisfying
\begin{equation}\label{eq:count}
 \#(\mathcal R\cap[2^m,2^{m+1}))\le C(1+m)^B
 \qquad(m\in\Z,\ m\ge0).
\end{equation}
Set
\[
 S_{\mathcal R,*}^gf=\sup_{R\in\mathcal R}|S_R^gf|.
\]
For $t\ge0$, write
\[
 L_1(t)=1+\log(1+t),\qquad
 L_2(t)=\log\log(e^e+t),\qquad L_3(t)=1+\log L_2(t).
\]
In particular, $L_1(t)\asymp\log(2+t)$ for $t\ge0$.
The set $\mathcal R$ is independent of the spatial variable. We take the supremum of the empty family of absolute values to be zero.

\begin{thm}\label{thm:sparse}
Let $n\ge2$ and $C>0$.
\begin{enumerate}
\item If $\mathcal R\in\mathcal A_{0,C}$, then on every closed Riemannian $n$-manifold,
\[
 \|S_{\mathcal R,*}^gf\|_2\lesssim_{g,C}\|f\|_2,\qquad f\in L^2(M).
\]
In particular, for $f\in L^2$, $S_R^g f\to f$ almost everywhere as $R\to\infty$ through $\mathcal R$.
\item Let $B>0$ and let $\omega$ be as in Theorem~\ref{thm:main}. The following assertions are equivalent:
\begin{enumerate}
\item $\displaystyle\liminf_{t\to\infty}\frac{\omega(t)}{L_2(t)}>0$;
\item On every closed Riemannian $n$-manifold, $\|S_{\mathcal R,*}^gf\|_2\lesssim_{g,\omega,B,C}\|f\|_{\omega,g}$, for $f\in X_\omega(M,g)$, uniformly in $\mathcal R\in\mathcal A_{B,C}$;
\item On every such manifold, $\|S_{\mathcal R,*}^gf\|_{2,\infty}\lesssim_{g,\omega,B,C}\|f\|_{\omega,g}$, for $f\in X_\omega(M,g)$, uniformly in $\mathcal R\in\mathcal A_{B,C}$;
\item On every such manifold and for every $\mathcal R\in\mathcal A_{B,C}$, $S_R^gf\to f$ almost everywhere as $R\to\infty$ through $\mathcal R$ whenever $\|f\|_{\omega,g}<\infty$;
\item On every such manifold and for every $\mathcal R\in\mathcal A_{B,C}$, $S_{\mathcal R,*}^gf<\infty$ almost everywhere for every $f\in C(M;\R)$ with $\|f\|_{\omega,g}<\infty$.
\end{enumerate}
The equivalence remains valid on any fixed nonempty closed smooth $n$-manifold if $g$ and $\mathcal R$ are allowed to vary.
\end{enumerate}
\end{thm}

\begin{thm}\label{thm:sparsediv}
Let $n\ge2$, $B,C>0$ and let $\omega$ be as in Theorem~\ref{thm:main}. Suppose that
\begin{equation}\label{eq:sparse-liminf}
 \liminf_{t\to\infty}\frac{\omega(t)}{L_2(t)}=0.
\end{equation}
Given a nonempty closed smooth $n$-manifold $M$ and $0<\varepsilon<1$, there exist a smooth Riemannian metric $g$, a set $\mathcal R\in\mathcal A_{B,C}$ and $f\in C(M;\R)$ such that
\[
 \|f\|_{\omega,g}<\infty,\qquad
 \vol_g\{x:\limsup_{\substack{R\to\infty\\R\in\mathcal R}}|S_R^gf(x)|=\infty\}
 >(1-\varepsilon)\vol_g(M).
\]
If $M=\T^n$, the metric $g$ can be chosen in any prescribed $C^\infty$ neighborhood of the standard flat metric.
\end{thm}

The sharpness assertions concern all smooth metrics and, in the sparse
case, all radius sets in $\mathcal A_{B,C}$; they do not assert failure for
each fixed metric or each fixed radius set. In particular, the dyadic
sequence requires no logarithmic weight.

The main difficulty in the necessity is the simultaneous control of
the order $N$ of the matrix used in the counterexamples
of~\cite{Zhang,CFLL} and the angular frequency $\Lambda$ of the
quasimodes. Lemma~\ref{lem:local} gives an oscillation of order $\log N$
in a thin spectral window when $\Lambda\ge N^A$, where $A$ depends on the prescribed smoothness of the perturbation.
The choices
\[
 \Lambda=N^A,\qquad
 N\asymp(\log\Lambda)^B,
\]
respectively, lead to the single- and double-logarithmic thresholds.
The conformal perturbations can be localized in a product region of
any prescribed closed manifold. This yields the large divergence
sets in Theorems~\ref{thm:div} and~\ref{thm:sparsediv}.

The paper is organized as follows. Section~\ref{sec:estimates}
proves the maximal estimates and the divergence results.
Section~\ref{sec:flat} establishes the transference principle
among closed flat manifolds.

Throughout the paper, $\|\cdot\|_p$ denotes the norm on $L^p(M,\dd V_g)$
unless otherwise specified, and
\[
 \|F\|_{2,\infty}=\sup_{a>0}a\,[\vol_g\{x\in M:|F(x)|>a\}]^{1/2}.
\]
Here $\vol_g(E)=\int_E\dd V_g$, and $\langle\cdot,\cdot\rangle_g$
denotes the inner product on $L^2(M,\dd V_g)$.
The symbol $\mathbf 1_E$ denotes the indicator of a set $E$,
$\#E$ its cardinality, and $|E|$ its Lebesgue measure in Euclidean
or flat coordinates (or the indicated product measure).
We write $\N=\{1,2,\ldots\}$, $\Z_{\ge0}=\{0,1,\ldots\}$ and
$\T=\R/\Z$. All logarithms are natural unless otherwise specified. The notations $A\lesssim B$ and $A\asymp B$ mean,
respectively, $A\le CB$ and $A\lesssim B\lesssim A$, for a positive
constant independent of the varying parameters. Dependence on
fixed parameters is indicated when relevant.

\section{Sharp logarithmic estimates for spectral partial sums}\label{sec:estimates}
We first consider unrestricted radii. For $f\in X_\omega(M,g)$,
orthogonality and the Rademacher--Menshov inequality
\cite{Men,Rad} give
\[
 \|S_*^g f\|_2^2
 \lesssim\sum_{j\ge1}\log^2(2+j)\|\Pi_{\lambda_j}^g f\|_2^2.
\]
By the Weyl estimate~\cite{Hor}, $j\lesssim_g(1+\lambda_j)^n$. Under
Theorem~\ref{thm:main}(i) it follows that
\[
 \|S_*^g f\|_2^2
 \lesssim_g\sum_{j\ge1}\log^2(2+\lambda_j)\|\Pi_{\lambda_j}^g f\|_2^2
 \lesssim_{g,\omega}\|f\|_{\omega,g}^2.
\]
For restricted radii the dyadic endpoints can be handled without
a logarithmic loss.
Let $T_m^g=e^{-2^{-2m}P_g^2}$, $m\in\Z_{\ge0}$. Since the heat semigroup on $M$ is a symmetric diffusion semigroup, its maximal theorem (see \cite{Stein}) gives
\[
 \left\|\sup_{m\ge0}|T_m^gf|\right\|_2\lesssim\|f\|_2.
\]
Set $d_m(\lambda)=\one_{[0,2^m]}(\lambda)-e^{-(2^{-m}\lambda)^2}$.
Since
\[
 |d_m(\lambda)|\le
 \begin{cases}
  (2^{-m}\lambda)^2,& 0\le\lambda\le2^m,\\
  e^{-(2^{-m}\lambda)^2},&\lambda>2^m,
 \end{cases}
 \qquad
 \sup_{\lambda\ge0}\sum_{m\ge0}|d_m(\lambda)|^2\lesssim1,
\]
the spectral theorem yields
\[
 \sum_{m\ge0}\|(S_{2^m}^g-T_m^g)f\|_2^2
 =\sum_{\lambda}\sum_{m\ge0}|d_m(\lambda)|^2
                  \|\Pi_\lambda^gf\|_2^2\lesssim\|f\|_2^2,
\]
and hence
\begin{equation}\label{eq:dyadicmax}
 \left\|\sup_{m\ge0}|S_{2^m}^gf|\right\|_2\lesssim\|f\|_2.
\end{equation}

\begin{prop}\label{prop:sparse}
Let $(M,g)$ be a closed Riemannian $n$-manifold, $n\ge2$, $f\in L^2(M)$ and $\mathcal R\subset[0,\infty)$. Suppose that $K_m=\#(\mathcal R\cap[2^m,2^{m+1}))<\infty$ for each $m\ge0$. Let $D_m^g=S_{2^{m+1}}^g-S_{2^m}^g=\one_{(2^m,2^{m+1}]}(P_g)$. Then
\[
 \|S_{\mathcal R,*}^gf\|_2^2
 \lesssim_g \|f\|_2^2+
 \sum_{m\ge0}\log^2(2+K_m)\|D_m^gf\|_2^2.
\]
\end{prop}
\begin{proof}
Write $2^m\le R_{m,1}<\cdots<R_{m,K_m}<2^{m+1}$ for the radii in this interval and set $R_{m,0}=2^m$. By orthogonality,
\[
 \sum_{i=1}^{K_m}\|(S_{R_{m,i}}^g-S_{R_{m,i-1}}^g)f\|_2^2
 \le \|D_m^g f\|_2^2.
\]
The finite Rademacher--Menshov inequality gives
\[
 \left\|\max_{1\le i\le K_m}|(S_{R_{m,i}}^g-S_{2^m}^g)f|\right\|_2^2
 \lesssim\log^2(2+K_m)\|D_m^gf\|_2^2.
\]
The maximum is zero if $K_m=0$. Combining this inequality with
\eqref{eq:dyadicmax} and the finitely many spectral cutoffs below one,
\[
 \|S_{\mathcal R,*}^g f\|_2^2
 \lesssim_g\|f\|_2^2+
 \sum_{m\ge0}
 \left\|\max_{1\le i\le K_m}|(S_{R_{m,i}}^g-S_{2^m}^g)f|\right\|_2^2.
\]
This proves the proposition.
\end{proof}

If $K_m\le C$, Proposition~\ref{prop:sparse} immediately gives
the unweighted estimate. If $K_m\le C(1+m)^B$, $B>0$, then
\[
 \log(2+K_m)\lesssim_{B,C}\log(2+m)
 \asymp L_2(\lambda)\qquad (2^m<\lambda\le2^{m+1}),
\]
and consequently
\[
 \|S_{\mathcal R,*}^gf\|_2
 \lesssim_{g,B,C}\|L_2(P_g)f\|_2 .
\]
This proves the strong-type estimates under the asserted conditions on
$\omega$ and hence the corresponding weak-type bounds.
For unrestricted radii or for the weighted estimate along
$\mathcal R\in\mathcal A_{B,C}$, approximate $f$ in $X_\omega(M,g)$
by finite spectral sums $f_j$. In the case $B=0$, use $L^2(M)$ instead.
Writing $\mathcal R=[0,\infty)$ for unrestricted radii, for $a>0$ we have
\[
 \vol_g\left\{\limsup_{\substack{R\to\infty\\R\in\mathcal R}}
                  |S_R^gf-f|>a\right\}
 \le\frac{4}{a^2}
 \left(\|S_{\mathcal R,*}^g(f-f_j)\|_2^2+\|f-f_j\|_2^2\right)
 \longrightarrow0.
\]
Thus the claimed almost everywhere convergence follows. Since on each
bounded radius interval there are finitely many spectral cutoffs,
almost everywhere convergence implies almost everywhere finiteness of
the corresponding maximal functions. This proves the sufficiency parts
of Theorems~\ref{thm:main} and~\ref{thm:sparse}.

For the converse, we first establish a local oscillation estimate in a
thin spectral window. We use normalized Lebesgue measure on $\T=\R/\Z$. For an open arc $I\subset\T$, set $D_I=I\times\T$ and $\pi_1(x,\theta)=x$. In Lemma~\ref{lem:local} and its proof, unadorned norms of functions
of $x$ alone or of $(x,\theta)$ refer to the flat measure in the
corresponding variables, with zero extension when a function is
supported in a strip. The $C^s$ norm is the maximum of the supremum
norms of all coordinate derivatives of order at most $s$.

\begin{lem}\label{lem:local}
Fix an open arc $I$ with $0<|I|<1$, an integer $s\ge2$ and $0<\eta<1/8$. Let
\[
 \begin{gathered}
 A=100(s+1),\quad \Lambda\ge N^A,\quad E=4\pi^2\Lambda^2,\\
 \tau=\Lambda^{-s-3},\quad a=\sqrt E,\quad R_i=\sqrt{E+i\tau}\ (1\le i\le N),
 \end{gathered}
\]
where $N,\Lambda\in\N$. For all sufficiently large $N$ and all such $\Lambda$, there exist real-valued $h,u\in C_c^\infty(D_I)$ with
\begin{equation}\label{eq:small}
 \begin{gathered}
 \|h\|_{C^s}<\eta,\qquad |\pi_1(\supp\nabla h)|<\eta |I|,\\
 \|u\|_\infty\le C,\qquad
 \|\partial^\gamma u\|_\infty\le C_\gamma\Lambda^{|\gamma|}
 \quad(\gamma\in\Z_{\ge0}^2).
 \end{gathered}
\end{equation}
Here $u(x,\theta)=\varphi_\Lambda(\theta)U(x)$, with
$\varphi_m(\theta)=\sqrt2\cos(2\pi m\theta)$ for $m\in\N$ and
a real $U\in C_c^\infty(I)$. The functions $h,u$ are extended by zero
outside $D_I$. Let $b$ be a smooth real-valued function on $\T^2$ satisfying $\|b-h\|_{L^\infty(D_I)}\le\tau^2$, and set $g_b=e^b(\dd x^2+\dd\theta^2)$. Then there exists a measurable set $B_I\subset D_I$ (which may depend on $b$) such that
\begin{equation}\label{eq:localmax}
 \max_{1\le i\le N}|(S_{R_i}^{g_b}-S_a^{g_b})u(z)|\ge c\log N,
 \qquad z\in B_I.
\end{equation}
More precisely, with
\[
 \Theta_\Lambda=\{\theta\in\T:|\varphi_\Lambda(\theta)|\ge1/2\},
 \qquad B_I=(X_I\times\Theta_\Lambda)\setminus E_I,
\]
$X_I$ is a union of disjoint subintervals of $I$ with $|X_I|\ge c|I|$
and $E_I\subset D_I$ is measurable with $|E_I|=o(|I|)$ as $N\to\infty$,
uniformly in $b$ and $\Lambda\ge N^A$. The constants $c,C,C_\gamma$ are independent of $N,\Lambda,I,s,\eta$;
the lower bound on $N$ may depend on $I,s,\eta$.
\end{lem}

\begin{proof}
The construction is based on~\cite[Section~6]{Zhang}. The essential point
is to obtain estimates under the sole scale restriction
$N\le\Lambda^{1/A}$. Constants in intermediate estimates may depend on
$I,s,\eta$ and the fixed cutoffs, but not on $N,\Lambda$ or the matrix indices.

Let $\mathcal P(z)=\prod_{i=1}^N(z-i)$ and let $\mu_j\in(j,j+1)$, $1\le j<N$, be the roots of $\mathcal P'$. Put $c_{ij}=(i-\mu_j)^{-1}$ for $1\le i\le N$, $1\le j<N$.
In what follows, sums in $i$ and $j$ run over these index sets
unless a different range is indicated. The partial fraction expansions of $\mathcal P'/\mathcal P$ and $\mathcal P''/\mathcal P'$ give
\begin{equation}\label{eq:matrix}
 \sum_i c_{ij}=0,\qquad \sum_j c_{ij}=2(\mathsf H_{i-1}-\mathsf H_{N-i}),
 \qquad \mathsf H_l=\sum_{q=1}^l q^{-1},\quad \mathsf H_0=0.
\end{equation}
Using $\sum_i c_{ij}=0$ and $|i-\mu_j|\ge1/2$ for all integers $i$ other than a nearest one, we obtain
\begin{equation}\label{eq:distance}
 \operatorname{dist}(\mu_j,\Z)\ge(2N)^{-1},\quad |c_{ij}|\le2N.
\end{equation}

In a lift of $I$ to $\R$, divide its middle quarter into $N$ intervals
of length $4w=|I|/(4N)$, with centers $x_1<\cdots<x_N$. Put
\[
 d=\eta w,\qquad r_i=|x-x_i|,\qquad J_i=\{x:r_i<3w/2\}.
\]
Choose a fixed nondecreasing $\chi\in C^\infty(\R)$ with $\chi=0$ on $(-\infty,0]$ and $\chi=1$ on $[1,\infty)$. Put
\[
 k=2\pi\sqrt{2\Lambda-1},\quad \kappa=\Lambda^{3/4},\quad
 \psi(r)=\int_0^r\chi((t-w)/d)\dd t\qquad(r\ge0).
\]
Extend the middle half of $I$ to the right by $\ell\in[0,|I|/16]$ and denote the resulting interval by $J$. Write $t=\operatorname{dist}(x,\partial J)$ and define $H=-\partial_x^2+Q$, where
\[
 Q(x)=
 \begin{cases}
 \Lambda^{1/2}\psi'(r_i)^2-\Lambda^{1/4}\psi''(r_i)
       +\tau i\chi((2w-r_i)/d),&r_i\le2w,\\
 \sqrt\Lambda+(2k^2-\sqrt\Lambda)\chi(2-t/d),
       &x\in J,\ \min_i r_i>2w,\\
 2k^2\chi(1-t/d),&x\notin J.
 \end{cases}
\]
The pieces agree to all orders at their endpoints. Thus $Q\in C_c^\infty(I)$ and
\[
 \|\partial_x^m Q\|_\infty\lesssim_m \Lambda N^m,\qquad
 |Q|\lesssim k\quad\text{on }J_0=\{x\in J:t\ge2d\}.
\]
The latter estimate uses $\Lambda^{1/4}N\le\Lambda^{1/2}$. On $J_i$ set $p_i=C_i e^{-\Lambda^{1/4}\psi(r_i)}$, where $C_i>0$
is chosen so that $\|p_i\|_{L^2(J_i)}=1$. Extend $p_i$ by zero as an
$L^2$ function; the smooth cutoffs will be introduced below. Then
\begin{equation}\label{eq:pi}
 Hp_i=\tau i p_i\quad\text{on }J_i,\qquad
 (3w)^{-1/2}\le C_i\le(2w)^{-1/2},\qquad p_i=C_i\quad(r_i\le w).
\end{equation}

Next consider the solutions of $Hy=k^2y$ decaying toward the two
endpoints of $J$, each prescribed by $e^{k(t-d)}$ for $t\le d$ at its
respective endpoint. On the interval from $x_N+2w$ to $\sup J-2d$ the
equation is
\[
 y''+\nu^2y=0,\qquad \nu^2=k^2-\sqrt\Lambda>0.
\]
Changing $\ell$ from $0$ to $\pi/\nu<|I|/16$ reverses the Cauchy data
of the left solution at the right junction, while the right solution's
data there are unchanged. The Wronskian therefore vanishes for some $\ell$.
This gives a nonzero real solution $y$ having
$y=C_\pm e^{k(t-d)}$ at the two ends ($t\le d$).
Normalize $y$ and choose the solution $v$ of $Hv=k^2v$ by
\[
 y(x_1)^2+(y'(x_1)/k)^2=1,\qquad
 (kv(x_1),v'(x_1))=(-y'(x_1)/k,y(x_1)).
\]
Then
\begin{equation}\label{eq:odebound}
 yv'-y'v=1,\qquad
 \sup_{J_0}(|y|+|y'|/k+k|v|+|v'|)\lesssim1,\qquad
 \sup_J|y|\lesssim k.
\end{equation}
Indeed, for $z=y,kv$,
\[
 |(z'^2+k^2 z^2)'|=|2Qzz'|
 \le (|Q|/k)(z'^2+k^2z^2)
\]
on $J_0$. Gronwall's inequality gives the second estimate in \eqref{eq:odebound}. In the end regions $0<t<2d$, $Q_t\le0$, so
\[
 (y_t^2+(k^2-Q)y^2)_t=-Q_ty^2\ge0.
\]
Between $2d$ and the point where $Q=k^2$ we have $|y_t|\lesssim k$, whence $|y|\lesssim k$. In the remaining region $Q\ge k^2$, $y^2$ is convex in $t$ and $(y^2)_t\ge0$ for $t\le d$. This gives the last estimate in \eqref{eq:odebound}.

Let $\chi_i(x)=\chi((x-x_i)/d)$ and set
\[
 \mathfrak b=\sum_i\frac{\chi_i''v+2\chi_i'v'}{p_i},\qquad
 W_0=2\kappa\mathfrak b\cos(2\pi(2\Lambda-1)\theta),\qquad
 h=\log\left(1-\frac{Q+\tau W_0}{E}\right).
\]
Each summand in $\mathfrak b$ is defined on the support of $\chi_i'$ and extended by zero. There $p_i=C_i$ and $v''=(\tau i-k^2)v$. By \eqref{eq:pi}, \eqref{eq:odebound} and $d^{-1}\lesssim N\le k$,
\[
 \|\partial_x^m\mathfrak b\|_\infty\lesssim_m Nk^m,\qquad
 \left\|\frac{Q+\tau W_0}{E}\right\|_{C^s}
 \lesssim_s \Lambda^{-1}N^s+\tau\kappa N\Lambda^s/E=o(1).
\]
Consequently, $\|h\|_{C^s}<\eta$ and $\|h\|_\infty\lesssim\Lambda^{-1}$.
The variation of $Q$ and the support of $\mathfrak b$ in each cell have total
length at most $5d$; including both end regions,
\[
 |\pi_1(\supp\nabla h)|\le(5N+4)d<\eta|I|.
\]

Fix $1\le j<N$ and write
\[
 S_j=\sum_i c_{ij}p_i,\qquad Z_j=S_j\varphi_\Lambda,\qquad
 F_j=v\sum_i c_{ij}\chi_i.
\]
By \eqref{eq:matrix}, $\supp F_j\subset[x_1,x_N+d]$. On $J_i$ define $\mathfrak a_i$ by $\mathfrak a_i(x_i)=0$ and
\[
 p_i^2\mathfrak a_i'=\int_{\inf J_i}^x p_i(t)^2\dd t-\chi_i-\chi_i'yv.
\]
Outside $(x_i,x_i+d)$, monotonicity of $p_i$ bounds the tail
integrals by $3wp_i(x)^2$. On $(x_i,x_i+d)$, $p_i=C_i$ and
$|yv|\lesssim k^{-1}$. It follows that
$\|\mathfrak a_i'\|_\infty+\|\mathfrak a_i\|_\infty\lesssim1$.
Using $1+(yv)'=2yv'$ in \eqref{eq:odebound},
\begin{equation}\label{eq:cancel1}
 \begin{aligned}
 (H-k^2)F_j&=-\mathfrak b S_j,\\
 (H-\tau i)(p_i \mathfrak a_i)&=-p_i^{-1}(p_i^2\mathfrak a_i')'=\mathfrak b y-p_i\quad\text{on }J_i.
 \end{aligned}
\end{equation}

For $K=J_i,J$, set $\zeta_K(x)=\chi(4\operatorname{dist}(x,\partial K)/d-1)$ on $K$ and zero outside. For $(K,q_0)=(J_i,p_i),(J_i,p_i \mathfrak a_i),(J,y)$, we have
\begin{equation}\label{eq:cut}
 \|(1-\zeta_K)q_0\|_{L^2(K)}
 +\|2\zeta_K'q_0'+\zeta_K''q_0\|_{L^2(K)}
 \lesssim e^{-c_{I,\eta}\Lambda^{1/4}/N}.
\end{equation}
For the first two pairs, $\psi(r_i)\ge w/8$ near the endpoints. For $y$, we use $y=C_\pm e^{k(t-d)}$ with $|C_\pm|\lesssim k$ for $t\le d/2$. As $\Lambda^{1/4}/N\ge\Lambda^{1/4-1/A}$, all polynomial factors in
$N,\Lambda$ (including $\tau^{-1}$) are absorbed into the exponential.
Below such errors are denoted by $O(\Lambda^{-10})$.

Let $L=-\Delta+Q-E$, where $\Delta$ is the flat Laplacian. Define
\[
 \begin{aligned}
 G_j&=\kappa\mathfrak b S_j\varphi_{3\Lambda-1}-\mathfrak b y\varphi_{3\Lambda-2},\\
 V_j&=\varphi_\Lambda\sum_i\zeta_{J_i}p_i(c_{ij}+\tau \mathfrak a_i)
      +\varphi_{\Lambda-1}(\tau\kappa F_j-\zeta_J y/\kappa)
      -\frac{\tau G_j}{8E}.
 \end{aligned}
\]
All products containing $\mathfrak b$ are supported in $\bigcup_i\supp\chi_i'$, and $V_j\in C_c^\infty(D_I)$. Disjointness of the $J_i$ and \eqref{eq:distance}, \eqref{eq:odebound} give
\[
 \|S_j\|_2\lesssim N^{3/2}\le N^2,\quad
 \|F_j\|_2\lesssim N^2/k,\quad \|G_j\|_2\lesssim\kappa N^3.
\]
On $\supp\chi_i'$ the function $S_j$ is constant and $y^{(m)}=O(k^m)$ for $0\le m\le2$. Thus
\begin{align*}
 \|\partial_x^2G_j\|_2&\lesssim\kappa N^3 k^2,\\
 \|(L-8E)G_j\|_2&\lesssim\kappa N^3\Lambda,\\
 \|V_j-Z_j+\varphi_{\Lambda-1}\zeta_J y/\kappa\|_2
 &\lesssim\tau\kappa N^3+O(\Lambda^{-10}).
\end{align*}
For the second estimate, note that $|4\pi^2m^2-9E|\lesssim\Lambda$ for $m=3\Lambda-1,3\Lambda-2$ and $\|Q\|_\infty\lesssim\Lambda$.

Using the product formula for cosines and $\zeta_J=1$ on
$\supp\mathfrak b$, we get the following identities with remainder
functions $e_1,e_2$ in $L^2(D_I)$:
\[
 W_0 V_j=\kappa\mathfrak b S_j\varphi_{\Lambda-1}-\mathfrak b y\varphi_\Lambda+G_j+e_1,
 \qquad \|e_1\|_2\lesssim\tau\kappa^2N^4+O(\Lambda^{-10}).
\]
On angular frequency $\Lambda-1$ the operator $L$ reduces to $H-k^2$. Since $(i-\mu_j)c_{ij}=1$, \eqref{eq:cancel1} and \eqref{eq:cut} give
\[
 \begin{aligned}
 (L/\tau-\mu_j)V_j
   &=\mathfrak b y\varphi_\Lambda-\kappa\mathfrak b S_j\varphi_{\Lambda-1}
     +\mu_j\varphi_{\Lambda-1}\zeta_J y/\kappa-LG_j/(8E)+e_2,\\
 \|e_2\|_2&\lesssim\tau\kappa N^4+O(\Lambda^{-10}).
 \end{aligned}
\]
The non-exponential terms of $e_2$ are
\[
 \tau\varphi_\Lambda\sum_i(i-\mu_j)\zeta_{J_i}p_i \mathfrak a_i
 -\mu_j\tau\kappa F_j\varphi_{\Lambda-1}
 +\frac{\mu_j\tau G_j}{8E}.
\]
Adding the preceding identities and using $-\Delta-Ee^h=L+\tau W_0$
gives the key quasimode estimate
\begin{align}
 &\|V_j-Z_j\|_2+\tau^{-1}\|(-\Delta-Ee^h-\tau\mu_j)V_j\|_2\notag\\
 &\qquad\lesssim Nk/\kappa+N^3\kappa/\Lambda+\tau\kappa^2N^4
                   +\Lambda^{-10}\lesssim N^4\Lambda^{-1/4}.
 \label{eq:quasi}
\end{align}
Here we used $k\asymp\Lambda^{1/2}$ and $\kappa=\Lambda^{3/4}$.

In dimension two, $-\Delta_{g_b}=e^{-b}(-\Delta)$. On $D_I$ we have $|b-h|\le\tau^2$ and $|b|\lesssim\Lambda^{-1}$. From
\[
 (-\Delta_{g_b}-E-\tau\mu_j)V_j
 =e^{-b}\bigl[(-\Delta-Ee^h-\tau\mu_j)V_j
       +(E(e^h-e^b)+\tau\mu_j(1-e^b))V_j\bigr]
\]
and $\|V_j\|_2\lesssim N^2$ we obtain
\[
 \tau^{-1}\|(-\Delta_{g_b}-E-\tau\mu_j)V_j\|_{L^2(\T^2,g_b)}
 \lesssim N^4\Lambda^{-1/4}+(E\tau+N\Lambda^{-1})N^2
 \lesssim N^4\Lambda^{-1/4}.
\]
Set $Q_i^b=S_{R_i}^{g_b}-S_a^{g_b}=\one_{(E,E+i\tau]}(-\Delta_{g_b})$. By \eqref{eq:distance}, for $\xi\in\R$ and the indicated indices,
\[
 \left|\one_{(E,E+i\tau]}(\xi)-\one_{\{j<i\}}\right|
 \le\frac{2N}{\tau}|\xi-E-\tau\mu_j|.
\]
The spectral theorem and \eqref{eq:quasi} yield
\begin{equation}\label{eq:project}
 \|(Q_i^b-\one_{\{j<i\}})Z_j\|_{L^2(D_I)}
 \lesssim N^5\Lambda^{-1/4}.
\end{equation}
The spectral theorem is applied in $L^2(\T^2,g_b)$, while the input
and the residual are supported in $D_I$. Thus the constant is
independent of the extension of $b$ outside $D_I$.

Choose a fixed cutoff $b_0\in C_c^\infty((1/4,7/8))$ with $0\le b_0\le1$ and $b_0=1$ on $[1/3,3/4]$. Set
\[
 \widetilde c_i=\sum_{j<N}b_0(\mu_j/N)c_{ij},\qquad
 u=\sqrt{|I|/N}\,\varphi_\Lambda\sum_i \widetilde c_i\zeta_{J_i}p_i.
\]
By \eqref{eq:matrix},
\[
 \widetilde c_i=2b_0(i/N)(\mathsf H_{i-1}-\mathsf H_{N-i})
   +\sum_{j<N}\frac{b_0(\mu_j/N)-b_0(i/N)}{i-\mu_j}.
\]
On the support of $b_0(i/N)$, $|\mathsf H_{i-1}-\mathsf H_{N-i}|\lesssim1$.
The sum is bounded by $\|b_0'\|_\infty$. Hence
\[
 \sup_i|\widetilde c_i|\lesssim1,\qquad
 \|u\|_\infty\lesssim\sqrt{|I|/N}\,w^{-1/2}\lesssim1.
\]
Since $d^{-1}\le\Lambda^{1/4}$ for sufficiently large $N$,
\[
 |\psi^{(m)}|\le C_m d^{1-m}\ (m\ge1),\qquad
 |\partial_x^m(\zeta_{J_i}p_i)|\le C_m w^{-1/2}\Lambda^{m/4}.
\]
Differentiating the angular factor gives the derivative estimates in \eqref{eq:small}, with constants independent of $I$.

Let
\[
 X_I=\bigcup_{N/2<i<2N/3}\{r_i\le w/2\}.
\]
For $N/2<i<2N/3$,
\[
 \sum_{j<i}b_0(\mu_j/N)c_{ij}
 \ge\sum_{\lceil N/3\rceil\le j<i}\frac{1}{i-j}
 \gtrsim\log N .
\]
Consequently, on $\{r_i\le w/2\}\times \Theta_\Lambda$,
\[
 \left|\sqrt{|I|/N}\sum_{j<i} b_0(\mu_j/N)Z_j\right|\ge c_0\log N .
\]
By \eqref{eq:cut} and \eqref{eq:project},
\[
 \left\|Q_i^b u-\sqrt{|I|/N}\sum_{j<i}b_0(\mu_j/N)Z_j\right\|_{L^2(D_I)}
 \lesssim |I|^{1/2}N^{11/2}\Lambda^{-1/4}.
\]
Let $E_I$ be the set where at least one of these $N$ errors has absolute value exceeding one. Chebyshev's inequality gives
\[
 |E_I|\lesssim |I|N^{12}\Lambda^{-1/2}
 \le C_{I,s,\eta}|I|N^{12-A/2}=o(|I|).
\]
Take $B_I=(X_I\times \Theta_\Lambda)\setminus E_I$. Since $|X_I|\ge c|I|$ and $|\Theta_\Lambda|$ is a positive absolute constant, \eqref{eq:localmax} follows for sufficiently large $N$.
\end{proof}

We now use Lemma~\ref{lem:local} to prove both divergence theorems.
The same metric construction applies to unrestricted and sparse
radii, with different choices of the frequency scales.
\begin{proof}[Proof of Theorems~\ref{thm:div} and \ref{thm:sparsediv}]
Choose an embedded circle in a coordinate ball of $M$ and an annular
region in its normal bundle. The resulting open set has product
coordinates
\[ V=I_0\times\T\times F,\qquad F=\mathbb S^{n-2}. \]
Here $I_0$ is an open interval and $F$ is omitted if $n=2$.
Equip $F$ with a metric $g_F$ of volume one. In the case $n=2$,
products with $F$ and the terms $g_F,\dd V_F$ are omitted throughout. Fix an interval $I_*\Subset I_0$ with $0<|I_*|<1$ and prescribe the
metric $g_0=\dd x^2+\dd\theta^2+g_F$ near
$\overline{I_*}\times\T\times F$, extending it smoothly to $M$.
For $M=\T^n$, take $I_*=\T$, $F=\T^{n-2}$ (omitted if $n=2$),
and start with the standard flat metric.

In the product region we change only the first two factors of the metric, setting
\[
 g=e^{b(x,\theta)}(\dd x^2+\dd\theta^2)+g_F.
\]
For any interval $I\subset I_*$ (identified with an arc of $\T$),
extend the local test functions constantly in the $F$ variable
and by zero outside the product region. If $|c|\le1/8$ and $\|b-c-h\|_{L^\infty(D_I)}\le\tau^2$, then on the support of the quasimodes the operator $-\Delta_g$ acts on these functions as $e^{-c}e^{-(b-c)}(-\partial_x^2-\partial_\theta^2)$. Both the residual and the spectral distance in the proof of
Lemma~\ref{lem:local} are scaled by $e^{-c}$. Since the measures are
locally comparable, applying the spectral theorem in $L^2(M,g)$ gives
\begin{equation}\label{eq:productmax}
 \max_{1\le i\le N}|(S_{e^{-c/2}R_i}^g-S_{e^{-c/2}a}^g)u|
 \ge c_1\log N\qquad\text{on }B_I\times F.
\end{equation}
The description of $B_I$ and the measure of the error set are those of Lemma~\ref{lem:local}.

Fix an integer $q>n/2$ and put $\sigma=1/(2q+2)$. Choose an integer $s_0\ge2$ and $0<\eta_0<1/8$. On the torus we take $s_0$ large and $\eta_0$ small enough that $\|b\|_{C^{s_0}}<\eta_0$ implies that $g$ lies in the prescribed neighborhood. At stage $j$, let $s_j=s_0+j$ and choose
\[
 0<\eta_j<\tfrac12\min(\eta_{j-1},\rho_{j-1}),\qquad \rho_0=\eta_0.
\]
Let $O_j$ be the open set obtained from $I_*$ by removing the projections onto the $x$-axis of the supports of the gradients of the first $j-1$ perturbations. Choose finitely many pairwise disjoint open intervals $I$ with $\overline I\subset O_j$, each of length less than $2^{-j}$, covering $O_j$ except for a set of length less than $2^{-j}|I_*|$. The sum of the previous perturbations is constant, say $c_I$, on $D_I$. Apply Lemma~\ref{lem:local} on each of these intervals with parameters $s_j,\eta_j$.

Enumerate the selected intervals as $I_l$, $l\in\N$, in order
of construction. If $I_l$ belongs to stage $j$, write
\[
 A_l=100(s_j+1),\quad c_l=c_{I_l},\quad
 \tau_l=\Lambda_l^{-s_j-3},\quad
 a_l=2\pi\Lambda_l,\quad R_{l,i}=\sqrt{a_l^2+i\tau_l}
 \quad(1\le i\le N_l).
\]
Choose $N_l,\Lambda_l\in\N$ with $\Lambda_l\ge N_l^{A_l}$ so that
\begin{equation}\label{eq:scales}
 \begin{gathered}
 \Lambda_l^\sigma>\max(2^l,4\Lambda_{l-1}^2),\qquad
 \frac{l\omega(\Lambda_l^2)}{\log N_l}<2^{-l},\\
 [e^{-c_l/2}a_l,e^{-c_l/2}R_{l,N_l}]
 \subset(\Lambda_l^\sigma,\Lambda_l^2).
 \end{gathered}
\end{equation}
For $l=1$ we omit the term involving $\Lambda_{l-1}$. The parameters $I_l,s_j,\eta_j$ and $A_l$ in Lemma~\ref{lem:local} are fixed before choosing these scales.

For unrestricted radii, choose $T\to\infty$ along a sequence such that $\omega(T)/\log(2+T)\to0$ by \eqref{eq:liminf}, and put
\[
 N_l=\lfloor T^{1/(2A_l)}\rfloor,\qquad
 \Lambda_l=N_l^{A_l}.
\]
Then $\Lambda_l^2\le T$ and $\log N_l\sim\log T/(2A_l)$. By monotonicity,
\[
 \frac{l\omega(\Lambda_l^2)}{\log N_l}
 \le\frac{l\omega(T)}{\log N_l}\longrightarrow0.
\]

For sparse radii, fix $B,C>0$ and $0<\xi<\min(1,C/4)$. By \eqref{eq:sparse-liminf} choose $T\to\infty$ such that $\omega(T)/L_2(T)\to0$ and put
\begin{equation}\label{eq:sparse-scales}
 \Lambda_l=\lfloor T^{1/2}\rfloor,\qquad
 N_l=\lfloor\xi(\log\Lambda_l)^B\rfloor.
\end{equation}
Since $A_l$ is fixed, $\Lambda_l\ge N_l^{A_l}$ when $T$ is sufficiently large. Moreover,
\[
 \log N_l\sim B\log\log\Lambda_l\sim B L_2(T),\qquad
 \frac{l\omega(\Lambda_l^2)}{\log N_l}
 \le\frac{l\omega(T)}{\log N_l}\longrightarrow0 .
\]
Since $a_l=2\pi\Lambda_l$, $R_{l,N_l}/a_l\to1$ and
$|c_l|<\eta_0$, in both cases \eqref{eq:scales} holds for a suitable
choice of $T$. Denote by $X_l,E_l$ the sets $X_{I_l},E_{I_l}$
in Lemma~\ref{lem:local} for the $l$th strip and its local parameters.
By the uniform exceptional-set estimate, we may choose the scales so that
\[
 |E_l|\le2^{-l}|I_l|
\]
for every admissible metric perturbation. All scales are chosen before
constructing the corresponding local perturbation.

For either choice of scales define the finite clusters and their union:
\begin{equation}\label{eq:sparse-radii}
 \mathcal R_l=\{e^{-c_l/2}a_l\}\cup
       \{e^{-c_l/2}R_{l,i}:1\le i\le N_l\},\qquad
 \mathcal R=\bigcup_{l\ge1}\mathcal R_l.
\end{equation}
For the sparse choice, by \eqref{eq:scales}, $\min\mathcal R_{l'}>4\max\mathcal R_l$ for $l'>l$, so each dyadic interval meets at most one $\mathcal R_l$. If $[2^m,2^{m+1})$ meets $\mathcal R_l$, then
\[
 2^{m+1}>e^{-c_l/2}a_l\ge e^{-\eta_0/2}2\pi\Lambda_l>\Lambda_l,
 \qquad m+1>\log_2\Lambda_l\ge\log\Lambda_l.
\]
By \eqref{eq:sparse-scales}, taking $N_l$ sufficiently large,
\[
 \#(\mathcal R\cap[2^m,2^{m+1}))
 \le N_l+1\le2\xi(\log\Lambda_l)^B
 \le C(1+m)^B.
\]
Thus \eqref{eq:count} holds, even if a narrow spectral window straddles a dyadic endpoint, and $\mathcal R\in\mathcal A_{B,C}$. The set $\mathcal R$ is unbounded and has no finite accumulation point.

Let $\mathcal I_j=\{l:I_l\text{ belongs to stage }j\}$ and denote
by $h_l^{\rm loc}$ the local perturbation on $I_l$.
At the end of stage $j$ set
\[
 h_j=\sum_{l\in\mathcal I_j}h_l^{\rm loc},\qquad
 \rho_j=\min_{l\in\mathcal I_j}\tau_l^2,
\]
with $\rho_j=\eta_j$ if $\mathcal I_j$ is empty. The strips at the same stage are disjoint, so
\[
 \|h_j\|_{C^{s_j}}<\eta_j,\qquad
 |\pi_1(\supp\nabla h_j)|\le\eta_j|I_*|.
\]
Since $s_j\to\infty$ and $\sum_j\eta_j<\eta_0$, the sum $b=\sum_j h_j$ converges in every $C^s$ norm on the product region, including after extension by zero. For $l\in\mathcal I_j$,
\[
 \|b-c_l-h_l^{\rm loc}\|_{L^\infty(D_{I_l})}
 \le\sum_{m>j}\eta_m<\rho_j\le\tau_l^2,\qquad
 |c_l|<\eta_0.
\]
Hence \eqref{eq:productmax} holds for the final metric $g$ on each selected strip.

Fix this metric and let $u_l$ be the input on the $l$th strip. Set
\[
 v_l=\one_{(\Lambda_l^\sigma,\Lambda_l^2]}(P_g)u_l .
\]
Each $v_l$ is smooth and real-valued. Sobolev embedding and elliptic regularity give
\[
 \|w\|_\infty\le C_g\|(1+P_g)^qw\|_2,\qquad
 \|(1+P_g)^m u_l\|_2\le C_{g,m}\Lambda_l^m\quad(m\in\N).
\]
The second bound follows from \eqref{eq:small} and equivalence of
spectral and coordinate Sobolev norms. By the spectral theorem,
\begin{align*}
 \|\one_{(\Lambda_l^2,\infty)}(P_g)u_l\|_\infty
 &\le C_g\Lambda_l^{-2(q+2)}\|(1+P_g)^{2q+2}u_l\|_2\\
 &\le C_g'\Lambda_l^{-2}.
\end{align*}
For the low-frequency part, put $D=\Lambda_l^\sigma$ and let $w$ be a unit vector of $L^2(M,\dd V_g)$ in the range of $S_D^g$. Writing $u_l=\varphi_{\Lambda_l}(\theta)U_l(x)$, we integrate once by parts in $\theta$. Since $\|U_l\|_\infty\lesssim1$ and $\|\nabla_gw\|_2=\|P_gw\|_2\le D$, we obtain
\[
 |\langle u_l,w\rangle_g|\le C_g\Lambda_l^{-1}(1+D).
\]
Taking the supremum over $w$ and applying Sobolev embedding yields
\[
 \|S_D^gu_l\|_\infty\le C_g(1+D)^q\|S_D^gu_l\|_2
 \le C_g'\Lambda_l^{-1}(1+D)^{q+1}\lesssim_g\Lambda_l^{-1/2}.
\]
Hence, for the fixed metric $g$,
\[
 \sup_l\|v_l\|_\infty<\infty,\qquad
 \|v_l\|_{\omega,g}\le\omega(\Lambda_l^2)\|u_l\|_2
 \lesssim_g\omega(\Lambda_l^2).
\]

Define
\[
 f=\sum_{l\ge1}\frac{l}{\log N_l}v_l.
\]
Since $\omega\ge1$, \eqref{eq:scales} gives
\[
 \sum_l\frac{l}{\log N_l}
 \bigl(\|v_l\|_\infty+\|v_l\|_{\omega,g}\bigr)
 \lesssim_g\sum_l2^{-l}<\infty.
\]
It follows that $f\in C(M;\R)$ and $\|f\|_{\omega,g}<\infty$. By \eqref{eq:scales}, the spectral supports of the $v_l$ are disjoint, and the $l$th narrow window is contained in the $l$th spectral band. Thus for $1\le i\le N_l$,
\[
 (S_{e^{-c_l/2}R_{l,i}}^g-S_{e^{-c_l/2}a_l}^g)f
 =\frac{l}{\log N_l}(S_{e^{-c_l/2}R_{l,i}}^g-S_{e^{-c_l/2}a_l}^g)u_l.
\]
By \eqref{eq:productmax}, the maximum of these differences is at least
$c_1 l$ on $B_l\times F$, where
$B_l=(X_l\times\Theta_{\Lambda_l})\setminus E_l$ is the set furnished by
Lemma~\ref{lem:local} for the final metric and the parameters of the
$l$th strip.

We estimate the measure of the divergence set. Let
\[
 K=I_*\setminus\bigcup_{j\ge1}\pi_1(\supp\nabla h_j).
\]
Then $|K|>(1-\eta_0)|I_*|$. Almost every $x\in K$ belongs to a selected interval at every sufficiently large stage, since the sum of the uncovered lengths is bounded by $\sum_j2^{-j}|I_*|$. The lengths of these intervals tend to zero, and their indices $l$ tend to infinity. Let
\[
 \mathcal B=\bigcap_{m\ge1}\bigcup_{j\ge m}
                  \bigcup_{l\in\mathcal I_j}(B_l\times F)
\]
be the limsup of the good sets at successive stages. It remains to show, with respect to the product measure,
\begin{equation}\label{eq:full}
 |(K\times\T\times F)\setminus\mathcal B|=0.
\end{equation}

Let $\mathcal E_m\subset K\times\T\times F$ be the set of points
outside all the good sets at stages $j\ge m$. Fix an open arc $J_1\subset\T$ and a coordinate box $H_1\subset F$ of positive measure (omit $H_1$ if $n=2$). As $\Lambda_l\to\infty$, periodicity gives
\[
 \frac{|\Theta_{\Lambda_l}\cap J_1|}{|J_1|}
 \longrightarrow |\Theta_1|>0.
\] Since $|X_l|\ge c|I_l|$ and $|E_l|\le2^{-l}|I_l|$,
for all sufficiently large $l$,
\[
 |(B_l\times F)\cap(I_l\times J_1\times H_1)|
 \ge c_2|I_l|\,|J_1\times H_1|.
\]
The constant $c_2>0$ is independent of the box.
For almost every $x\in K$, take the successive selected intervals $I$
containing $x$. Write $(\mathcal E_m)_t$ for the section at the first coordinate $t$.
Then
\[
 \frac{1}{|I|}\int_I|(\mathcal E_m)_t\cap(J_1\times H_1)|\dd t
 \le(1-c_2)|J_1\times H_1|.
\]
Lebesgue differentiation in $x$, for a countable base of coordinate boxes,
gives
\[
 |(\mathcal E_m)_x\cap(J_1\times H_1)|
 \le(1-c_2)|J_1\times H_1|.
\]
The density theorem in the transverse variables implies $|(\mathcal E_m)_x|=0$.
By Fubini and the countable union over $m$, \eqref{eq:full} follows.

At each point of $\mathcal B$ there is a subsequence $l\to\infty$ with
\[
 \max_{R\in\mathcal R_l}|S_R^g f|\ge \frac{c_1 l}{2},
\]
where the finite cluster $\mathcal R_l$ is defined in \eqref{eq:sparse-radii}.
Thus $S_R^gf$ is unbounded along radii tending to infinity. On $\T^n$,
using $\dd V_g=e^b\dd x\dd\theta\dd V_F$ and $|b|\le\eta_0$,
\[
 \frac{\vol_g(\mathcal B)}{\vol_g(M)}
 \ge 1-e^{2\eta_0}\eta_0.
\]

For a general $M$, choose the initial extension of $g_0$ to have
arbitrarily small volume outside $I_*\times\T\times F$.
Indeed, keep the product metric on a thin outer collar of the
closed product region and scale down the metric elsewhere by a
smooth positive factor; other connected components may be scaled
down as well. This does not change the local computations.
Taking $\eta_0$ and the exterior volume sufficiently small proves
the two divergence theorems.
\end{proof}

The divergence theorems exclude all remaining assertions in
Theorems~\ref{thm:main} and~\ref{thm:sparse} when the corresponding
liminf vanishes. In particular, the following simultaneous
counterexamples hold for powers of logarithms.

\begin{cor}\label{cor:loglog}
Given $n\ge2$, a nonempty closed smooth $n$-manifold $M$ and $0<\varepsilon<1$, there exist a single smooth metric $g$ and a single $f\in C(M;\R)$ such that, for every $0\le\beta<1$ and $\alpha\ge0$,
\[
 \sum_\lambda[\log(2+\lambda)]^{2\beta}\|\Pi_\lambda^gf\|_2^2<\infty,
 \qquad
 \sum_\lambda[\log\log(e^e+\lambda)]^{2\alpha}\|\Pi_\lambda^gf\|_2^2<\infty,
\]
but $\limsup_{R\to\infty}|S_R^gf|=\infty$ on a set of relative volume greater than $1-\varepsilon$. On the torus, $g$ may be chosen arbitrarily close to the standard flat metric in the $C^\infty$ topology.
\end{cor}
\begin{proof}
Take $\omega(t)=\log(e^e+t)/\log\log(e^e+t)$. This is nondecreasing, is bounded below by one and satisfies \eqref{eq:liminf}. For each fixed $\beta<1$ and $\alpha\ge0$ both multipliers $[\log(2+t)]^\beta$ and $L_2(t)^\alpha$ are bounded by $C_{\alpha,\beta}\omega$. Theorem~\ref{thm:div} applies.
\end{proof}

\begin{cor}\label{cor:sparse-powers}
Given $n\ge2$, $B,C>0$, a nonempty closed smooth $n$-manifold $M$ and $0<\varepsilon<1$, there exist a single smooth metric $g$, a single $\mathcal R\in\mathcal A_{B,C}$ and a single $f\in C(M;\R)$ such that for every $0\le\alpha<1$,
\[
 \sum_\lambda L_2(\lambda)^{2\alpha}\|\Pi_\lambda^gf\|_2^2<\infty,
\]
but $\limsup_{R\to\infty,\,R\in\mathcal R}|S_R^gf|=\infty$ on a set of relative volume greater than $1-\varepsilon$. On the torus the metric may again be chosen arbitrarily close to the standard flat metric in the $C^\infty$ topology.
\end{cor}
\begin{proof}
Take $\omega(t)=L_2(t)/(1+\log L_2(t))$. Since $L_2\ge1$ and $u\mapsto u/(1+\log u)$ is nondecreasing on $[1,\infty)$, $\omega\ge1$. Moreover, $\omega=o(L_2)$ and $L_2^\alpha\lesssim_\alpha\omega$ for each $\alpha<1$. Apply Theorem~\ref{thm:sparsediv}.
\end{proof}

\begin{rem}
The divergence theorems also apply to locally bounded measurable weights $1\le\omega(t)=o(\log(2+t))$ and $1\le\omega(t)=o(L_2(t))$, respectively, without monotonicity. In either case use the finite nondecreasing majorant $\widetilde\omega(t)=\sup_{0\le u\le t}\omega(u)$, which satisfies the same little-$o$ condition. This argument does not apply to arbitrary nonmonotone weights satisfying only the liminf condition.
\end{rem}

\begin{rem}
The oscillation in Lemma~\ref{lem:local} is produced in a radius interval of length $O(N\tau/\Lambda)$. On the standard flat torus distinct eigenvalues have the form $2\pi\sqrt m$ with $m\in\Z_{\ge0}$, and neighboring distinct eigenvalues near $\Lambda$ are separated by at least $c/\Lambda$. Since $N\tau\to0$, the construction does not give the same oscillation for that spectrum. The sparse counterexamples still use clusters in such narrow intervals; in particular, they do not give a counterexample along integer radii.
\end{rem}

\section{Maximal estimates on closed flat manifolds}\label{sec:flat}
Let $n\ge2$ and let $G$ be a real symmetric positive definite $n\times n$
matrix. On $\T^n$ let $g_G$ be the flat metric with matrix $4\pi^2G^{-1}$.
Define
\[
 q_G(\xi)=(\xi^\top G\xi)^{1/2}\qquad(\xi\in\R^n).
\]
Then $P_G=\sqrt{-\Delta_{g_G}}$ has Fourier symbol $q_G(k)$,
$k\in\Z^n$.
Put
\[
 S_R^G=\one_{[0,R]}(P_G),\qquad
 S_*^G f(x)=\sup_{R\ge0}|S_R^G f(x)|.
\]
The Fourier coefficients are defined by
\[
 \widehat f(k)=\int_{\T^n} f(x)e^{-2\pi\mathrm i k\cdot x}\dd x,
 \qquad k\in\Z^n,
\]
where $\dd x$ is Haar probability measure.
For $D\ge1$ and $r\in\{2,(2,\infty)\}$, write
$L^r=L^2$ when $r=2$ and $L^r=L^{2,\infty}$ otherwise.
Denote by $C_G^r(D)$ the best constant in
\[
 \left\|\sup_{D\le R\le2D}|(S_R^G-S_D^G)f|\right\|_{L^r(\T^n)}
 \le C_G^r(D)\|f\|_2
\]
for $f\in L^2(\T^n)$ with Fourier support in
$\{k\in\Z^n:D<q_G(k)\le2D\}$.
For a closed flat Riemannian manifold $(M,g)$, let $C_M^r(D)$ be
the best constant in
\[
 \left\|\sup_{D\le R\le2D}|(S_R^g-S_D^g)f|\right\|_{L^r(M)}
 \le C_M^r(D)\|f\|_{L^2(M)},\qquad
 f=\one_{(D,2D]}(P_g)f\in L^2(M).
\]
Here and throughout this section, the metric is understood in the
notation $M$. All strong norms and weak quasi-norms are taken with
respect to the normalized volume measure
\[
 \dd\mu_g=\frac{\dd V_g}{\vol_g(M)},\qquad
 \|F\|_{2,\infty}
 =\sup_{a>0} a\,[\mu_g(\{x\in M:|F(x)|>a\})]^{1/2}.
\]
This normalization does not change the weighted spaces $X_\omega(M,g)$.

\begin{thm}\label{thm:transfer}
Let $n\ge2$, $r\in\{2,(2,\infty)\}$ and $\gamma,\alpha,\beta\ge0$. Set $W(t)=L_1(t)^\gamma L_2(t)^\alpha L_3(t)^\beta$. The following assertions are equivalent:
\begin{enumerate}
\item There exists a connected closed flat $n$-manifold $M_0$ such that $C_{M_0}^r(2^m)\lesssim W(2^m)$ for all $m\ge0$;
\item For every closed flat $n$-manifold $M$, $C_M^r(2^m)\lesssim_M W(2^m)$ for all $m\ge0$;
\item On every closed flat $n$-manifold $(M,g)$,
\[
 \|S_*^gf\|_{L^r(M)}\lesssim_g\|W(P_g)f\|_2,\qquad f\in X_W(M,g).
\]
\end{enumerate}
The constants may depend on $W$. Each assertion implies $S_R^gf\to f$ almost everywhere on every closed flat $n$-manifold whenever $W(P_g)f\in L^2$.
\end{thm}

\begin{proof}
Let $G,H$ be fixed positive definite matrices. Split the source
annulus into two parts
\[
 \mathcal K=\{k\in\Z^n:a<q_G(k)\le\sqrt2 a\},
 \qquad a=D,\sqrt2 D.
\]
Fix one part. Set $d_{\mathrm{sym}}=n(n+1)/2$ and choose a closed rational box of
symmetric matrices $X$, containing $G$ in its interior, on which
$0.95^2G\le X\le1.05^2G$ in the order of quadratic forms. Consider
the linear program given by the constraints
\[
 \begin{cases}
 l^\top Xl-k^\top Xk\ge\delta,&q_G(k)<q_G(l),\\
 l^\top Xl-k^\top Xk=0,&q_G(k)=q_G(l).
 \end{cases}
\]
for $k,l\in\mathcal K$, maximizing $\delta\in[0,1]$ over the box.
The case $\mathcal K=\varnothing$ is trivial. Taking $X=G$ ensures
that the maximum is positive. Choose a maximizing vertex $(X,\delta)$
of this polytope and take $d_{\mathrm{sym}}+1$ independent active
constraints there. Since $|k|,|l|\lesssim_G D$,
after clearing the fixed denominators the coefficient matrix has
integer entries of size $O_G(D^2)$ in its first $d_{\mathrm{sym}}$ columns and
$O_G(1)$ in its last column. The right-hand side is integral.
Cramer's rule yields
\begin{equation}\label{eq:delta}
 \delta\ge c_GD^{-2d_{\mathrm{sym}}}.
\end{equation}
No lower bound on the gaps of the original spectrum of $G$ is used.

Let $U=\frac{6}{5a}H^{-1/2}X^{1/2}$. For $k\in\mathcal K$,
\[
 1.14<q_H(Uk)\le 1.05\cdot(6/5)\sqrt2<1.79.
\]
By \eqref{eq:delta}, if $q_G(k)<q_G(l)$, then
\[
 q_H(Ul)-q_H(Uk)\ge c'_G D^{-2d_{\mathrm{sym}}-2}.
\]
Choose a dyadic number $Q\asymp_{G,H}D^{2d_{\mathrm{sym}}+4}$,
with a sufficiently large comparison constant. Round the entries of
$QU$ to obtain an integer matrix $B_{\mathrm{int}}$ (entrywise rounding
to the nearest integer). Since the least singular value of $U$ is bounded below by $c_{G,H}D^{-1}$, $B_{\mathrm{int}}$ is nonsingular. Moreover,
\begin{equation}\label{eq:round}
 |q_H(B_{\mathrm{int}}k/Q)-q_H(Uk)|\le C_{G,H}D/Q.
\end{equation}
Thus $Q<q_H(B_{\mathrm{int}}k)<2Q$ for all $k\in\mathcal K$, and
$q_G(k)<q_G(l)$ implies $q_H(B_{\mathrm{int}}k)<q_H(B_{\mathrm{int}}l)$. Frequencies with equal original lengths may be separated by rounding, but the cutoff taken after all members of such a group have entered the sum reproduces the original partial sum.

The integer matrix $B_{\mathrm{int}}$ gives a surjective homomorphism
$z\mapsto B_{\mathrm{int}}^\top z$ preserving Haar probability measure.
The ordered clusters therefore show that the maximal norm on
each part $\mathcal K$ is bounded by $C_H^r(Q)\|f\|_2$.
Combining the two parts and using $W(Q)\lesssim_{G,H,W}W(D)$ yields
\[
 C_H^r(2^m)\lesssim W(2^m)\ \ (m\ge0)
 \quad\Longrightarrow\quad C_G^r(2^m)\lesssim W(2^m)\ \ (m\ge0).
\]
Interchanging $G$ and $H$ gives the converse.

We next pass from annular estimates to global estimates on the torus. The dyadic maximal estimate \eqref{eq:dyadicmax} applies to the flat metric and gives
\[
 \left\|\sup_{m\ge0}|S_{2^m}^G f|\right\|_2\lesssim\|f\|_2.
\]
If $r=2$, square-sum the annular maximal estimates. If $r=(2,\infty)$, put
\[
 M_m f=\sup_{2^m\le R\le2^{m+1}}|(S_R^G-S_{2^m}^G)f|.
\]
For $\lambda>0$,
\[
 \lambda^2|\{\sup_{m\ge0}M_m f>\lambda\}|
 \le\sum_{m\ge0}\lambda^2|\{M_m f>\lambda\}|
 \lesssim\sum_{m\ge0}W(2^m)^2\|(S_{2^{m+1}}^G-S_{2^m}^G)f\|_2^2.
\]
Since $W$ is nondecreasing, in either case
\[
 \|S_*^G f\|_{L^r(\T^n)}
 \lesssim_{G,W}\left(
 \|f\|_2^2+\sum_{m\ge0}W(2^m)^2
 \|(S_{2^{m+1}}^G-S_{2^m}^G)f\|_2^2\right)^{1/2}
 \lesssim_{G,W}\|W(P_G)f\|_2.
\]
The low-frequency cutoffs are finite. Conversely, for functions
supported on a single annulus, $W(2D)\lesssim W(D)$ gives the annular
estimate from the global bound.

By Bieberbach's theorem (see \cite{Charlap}), a connected closed flat manifold is a quotient of a flat torus by a finite group of isometries acting freely. Pullback under this finite Riemannian covering preserves distribution functions for the normalized measures and commutes with spectral projections: the pullbacks constitute the invariant subspace. Thus the estimates on tori imply the corresponding estimates on closed flat manifolds. A disconnected manifold is treated componentwise.

It remains to transfer bounds from one connected flat quotient back to the tori. Write $M_0=(\T^n,g_H)/\Gamma$, where $\Gamma$ is a finite group of isometries acting freely, with identity $e_\Gamma$. Choose a small open ball $U_0$ of positive measure such that the translates of $\overline U_0$ under $\Gamma$ are pairwise disjoint. Given $0<\epsilon<1$, choose a fixed trigonometric polynomial $\chi$ with
\[
 |\chi|\ge1\text{ on }U_0,\qquad
 |\chi|\le\epsilon\text{ on }\gamma_0 U_0\ (\gamma_0\ne e_\Gamma),\qquad
 |\chi|\le3\text{ on }\T^n.
\]
Such a polynomial is obtained by uniform approximation of a continuous cutoff.

For each part $\mathcal K$ use the matrix $B_{\mathrm{int}}$ above. For
$j\in\supp\widehat\chi$, the additional normalized radial error is
\[
 |q_H((B_{\mathrm{int}}k+j)/Q)-q_H(B_{\mathrm{int}}k/Q)|\lesssim_{\chi,H}Q^{-1}.
\]
Thus \eqref{eq:delta} and \eqref{eq:round} ensure, on increasing the
constant in $Q\asymp D^{2d_{\mathrm{sym}}+4}$, that all frequency clusters lie in
the target annulus and are strictly ordered by the distinct
original lengths. For $f$ with Fourier support in $\mathcal K$ and $t\in\T^n$, set
\[
 F_t(z)=\sum_{\gamma_0\in\Gamma}\chi(\gamma_0 z)f(B_{\mathrm{int}}^\top\gamma_0 z+t).
\]
This is a $\Gamma$-invariant trigonometric polynomial, hence descends to $M_0$, and $\|F_t\|_2\le3(\#\Gamma)\|f\|_2$. Since each $\gamma_0\in\Gamma$ is an isometry, a common choice of radii recovers the original partial sums multiplied by $\chi(\gamma_0 z)$ in each summand. For $f$ with Fourier support in $\mathcal K$ and $\Gamma$-invariant
$F$ with Fourier support in the target annulus, put
\[
 M_{\mathcal K}f=\sup_{a\le R\le\sqrt2 a}|S_R^G f|,
 \qquad M'F=\sup_{Q\le R\le2Q}|(S_R^H-S_Q^H)F|.
\]
The latter is the target annular maximal operator on $M_0$,
pulled back to the torus. Since $|\chi(z)|\ge1$ on $U_0$, for $z\in U_0$ we obtain
\begin{equation}\label{eq:absorb}
 M_{\mathcal K}f(B_{\mathrm{int}}^\top z+t)
 \le M'F_t(z)+\epsilon\sum_{\substack{\gamma_0\in\Gamma\\\gamma_0\ne e_\Gamma}}M_{\mathcal K}f(B_{\mathrm{int}}^\top\gamma_0 z+t).
\end{equation}
Suppose first that $r=2$. Take $L^2$ norms in \eqref{eq:absorb} over $U_0\times\T^n$ in $(z,t)$ to obtain
\[
 |U_0|^{1/2}\|M_{\mathcal K}f\|_2\le 3(\#\Gamma)C_{M_0}^2(Q)\|f\|_2
 +\epsilon(\#\Gamma-1)|U_0|^{1/2}\|M_{\mathcal K}f\|_2.
\]
Choosing $\epsilon$ small enough, we absorb the last term and obtain the strong-type estimate.

For $r=(2,\infty)$, \eqref{eq:absorb} and the union bound give
\begin{align*}
 |U_0|\lambda^2|\{M_{\mathcal K}f>\lambda\}|
 &\le 4\int_{\T^n}\|M'F_t\|_{2,\infty}^2\dd t\\
 &\quad+4\epsilon^2(\#\Gamma)^3|U_0|\|M_{\mathcal K}f\|_{2,\infty}^2 .
\end{align*}
Taking the supremum over $\lambda>0$ and choosing
$4\epsilon^2(\#\Gamma)^3<1/2$ yields
\[
 \|M_{\mathcal K}f\|_{2,\infty}\lesssim_{U_0,\Gamma} C_{M_0}^{(2,\infty)}(Q)\|f\|_2 .
\]
All norms are finite for the trigonometric polynomials under consideration, so the absorption is justified. Combining the two parts of the annulus and using $W(Q)\lesssim W(D)$ proves the transfer from (i) to every flat torus. The preceding arguments now give the equivalence of (i)--(iii).

Finally, finite spectral sums are dense in the space with norm $\|W(P_g)\cdot\|_2$. The global weak $(2,2)$ estimate with this norm implies almost everywhere convergence by the same density argument used in Section~\ref{sec:estimates}.
\end{proof}

\begin{rem}
The argument does not require a lower bound for the gaps of the original
flat spectrum. The polynomial change of scale preserves all the
weights in Theorem~\ref{thm:transfer}. Let
$C_{\rm std}^2(D)=C_{4\pi^2 I_n}^2(D)$ for the standard flat metric,
where $I_n$ is the $n\times n$ identity matrix. In particular, the estimate
\[
 C_{\mathrm{std}}^2(D)\lesssim L_2(D)^2L_3(D)^{3/4}
\qquad(D\ge1)
\]
on the standard flat torus, which follows from~\cite[Theorem~1.1]{Torus} for $n=2$ and, if
$n\ge3$, under the hypotheses (2.1.1)--(2.1.2) of that paper, transfers to every closed flat manifold of the same
dimension. Consequently,
\[
 \|S_*^g f\|_2
 \lesssim_{g,\alpha}\|L_2(P_g)^\alpha f\|_2,\qquad \alpha>2,
\]
for $f\in X_{L_2^\alpha}(M,g)$ under the same hypotheses. Taking $W=1$ gives an unweighted
transference principle, but does not settle the unweighted
$L^2$ convergence problem on the standard flat torus.
\end{rem}

\par\bigskip
\noindent{\bfseries Acknowledgments}\par\nobreak\smallskip
This work was partially supported by the National Key R\&D Program of China
under Grant No.~2022YFA1005703.
J. Chen and D. Fan were partially supported by the National Natural Science
Foundation of China under Grant No.~12571109 (J. Chen and D. Fan) and
Grant No.~12371105 (D. Fan).

\par\medskip
\noindent{\bfseries Declaration of AI use}\par\nobreak\smallskip
During the preparation of this manuscript, the authors used ChatGPT to assist with mathematical computations, checking of parts of the proofs, and language editing.
The authors take full responsibility for the mathematical arguments and the final content of the manuscript.


\begin{thebibliography}{99}
\small\setlength{\itemsep}{2pt}
\bibitem{CS} A. Carbery and F. Soria, \href{https://doi.org/10.4171/RMI/76}{Almost-everywhere convergence of Fourier integrals for functions in Sobolev spaces, and an $L^2$-localisation principle}, Rev. Mat. Iberoam. \textbf{4} (1988), no.~2, 319--337.
\bibitem{Car} L. Carleson, \href{https://doi.org/10.1007/BF02392815}{On convergence and growth of partial sums of Fourier series}, Acta Math. \textbf{116} (1966), 135--157.
\bibitem{Charlap} L. S. Charlap, \href{https://doi.org/10.1007/978-1-4613-8687-2}{\emph{Bieberbach Groups and Flat Manifolds}}, Universitext, Springer-Verlag, New York, 1986.
\bibitem{Torus} J. Chen, D. Fan and S. Lin, The Lusin conjecture on $\T^n$ under double-logarithmic regularity,
\href{https://hexagonmath.org/2612.10945v3}{Hexagon:2612.10945v3}, preprint, 2026.
\bibitem{CFLL} J. Chen, D. Fan, S. Lin and Z. Liu, Sharp bounds and almost everywhere convergence of Bochner--Riesz means on closed manifolds,
\href{https://arxiv.org/abs/2612.43414v2}{arXiv:2612.43414v2}, preprint, 2026.
\bibitem{Euclidean} J. Chen, D. Fan, S. Lin and Z. Liu, The Lusin conjecture on $\R^n$ and a weak-type criterion,
\href{https://hexagonmath.org/2612.12888v1}{Hexagon:2612.12888v1}, preprint, 2026.
\bibitem{CDY} P. Chen, X. T. Duong and L. Yan, \href{https://doi.org/10.1090/proc/15973}{Almost everywhere convergence of spectral sums for self-adjoint operators}, Proc. Amer. Math. Soc. \textbf{150} (2022), no.~10, 4421--4431.
\bibitem{Hor} L. H\"ormander, \href{https://doi.org/10.1007/BF02391913}{The spectral function of an elliptic operator}, Acta Math. \textbf{121} (1968), 193--218.
\bibitem{Hunt} R. A. Hunt, On the convergence of Fourier series, in \emph{Orthogonal Expansions and Their Continuous Analogues}, D. T. Haimo (ed.), Southern Illinois University Press, Carbondale, IL, 1968, 235--255.
\bibitem{MMP} C. Meaney, D. M\"uller and E. Prestini, \href{https://doi.org/10.5802/aif.2303}{A.e. convergence of spectral sums on Lie groups}, Ann. Inst. Fourier (Grenoble) \textbf{57} (2007), no.~5, 1509--1520.
\bibitem{Men} D. Menchoff, \href{https://doi.org/10.4064/fm-4-1-82-105}{Sur les s\'eries de fonctions orthogonales}, Fund. Math. \textbf{4} (1923), 82--105.
\bibitem{Rad} H. Rademacher, \href{https://doi.org/10.1007/BF01458040}{Einige S\"atze \"uber Reihen von allgemeinen Orthogonalfunktionen}, Math. Ann. \textbf{87} (1922), 112--138.
\bibitem{Stein} E. M. Stein, \emph{Topics in Harmonic Analysis Related to the Littlewood-Paley Theory}, Annals of Mathematics Studies, vol.~63, Princeton University Press, Princeton, NJ, 1970.
\bibitem{Zhang} {\raggedright C. Zhang, Bochner--Riesz means and the Lusin conjecture on closed manifolds,
\mbox{\href{https://arxiv.org/abs/2612.26928v1}{arXiv:2612.26928v1}}, preprint, 2026.\par}
\end{thebibliography}
\end{document}